\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{tikz}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\tr}{\operatorname{tr}}

\title{The limiting central square of the sandpile identity}
\author{Nikita Kalinin}
\begin{document}
\renewcommand{\labelitemi}{$\bullet$}
\maketitle
\begin{abstract}
We determine the asymptotic size of the central square of
height two in the identity configuration of the Abelian
sandpile on a wired square. We prove that the ratio of its
side length to that of the ambient square converges to
$1-d=0.4168436263\ldots$, where $d$ is the positive solution of
$d(d+\tfrac12)(d+1)=1$, confirming the value announced by
Sportiello in 2015.

The proof constructs the continuum identity potential using
two affine transformations of its gradient graph, which
induce symmetries of the Apollonian band packing.
The construction combines the Apollonian triangulation
theorem of Levine, Pegden and Smart with a contracting
recursive decomposition. Kaiser's discrete rigidity estimate
then allows us to pass from the quadratic region of the
continuum potential to a square of constant height in the
discrete configuration.
\end{abstract}

\section{Statement and strategy}
For $m\ge1$ put $Q_m=\{-m,\ldots,m-1\}^2$, $Q_0=\varnothing$, and let $e_m$ be the sandpile identity with wired boundary. Define
\[
 b_m=\max\{k\in\{0,\ldots,m\}: e_m|_{Q_k}\equiv2\}.
\]
\begin{theorem}\label{thm:main}
Let $d$ be the unique positive solution of
\begin{equation}\label{eq:cubic}
 2d^3+3d^2+d-2=0.
\end{equation}
Then
\[
 \lim_{m\to\infty}\frac{b_m}{m}=1-d=0.416843626301105\ldots.
\]
Moreover the rescaled identity potential converges to a function $U$ on $[-1,1]^2$ satisfying
\begin{equation}\label{eq:center}
 U(x,y)=\frac{x^2+y^2-1-d^2}{2}
 \qquad (|x|,|y|\le 1-d).
\end{equation}
\end{theorem}
The value of the limiting distance
$d=0.583156373698894\ldots$ from the boundary, in the
normalization where the outer half-side is one, was
announced by Sportiello in 2015~\cite{Sportiello}.
Pegden and Smart~\cite{PSstable} subsequently discussed
the determination of the continuum limit of the square
sandpile identity using Sportiello's ansatz and the
theory of Apollonian triangulations developed in
\cite{LPStri,LPSmat}.
More recently, Kaiser~\cite{Kaiser} proved that the
central square of height two has a positive macroscopic
size and posed the problem of determining its limiting
relative side length.

There are two distinct difficulties in this problem.
The first is to identify the continuum identity potential.
The second is to show that a region of constant
Laplacian in the continuum limit corresponds to a
discrete region of exactly constant height, rather than
a region containing defects that disappear under
rescaling.

We address the first difficulty by constructing the
continuum potential recursively. The main observation
is that certain symmetries of the Apollonian band packing
lift to affine transformations of the gradient graph
of the potential. Two such transformations give a
recursive decomposition of the region between the
central square and the exterior boundary.
The compatibility conditions for this decomposition
produce equation~\eqref{eq:cubic}.

The remaining part of the domain is filled using the
Apollonian triangulation theorem of Levine, Pegden and
Smart. A contraction argument establishes the existence
of the limiting gradient graph, and a covering estimate shows that the Hessian
of the resulting potential belongs to the boundary
of the admissible set almost everywhere.

The proof was developed with extensive assistance
from ChatGPT and OpenAI Codex, through numerous
mathematical discussions and computational experiments. As the final ingredient, we use Kaiser's discrete quadratic growth estimate to exclude defects inside any strictly smaller
concentric square.

\section{The continuum identification criterion}\label{sec:criterion}
Write $\Delta_d f(x)=\sum_{|y-x|=1}(f(y)-f(x))$ on $\Z^2$. The unique integer potential $u_m$, zero off $Q_m$, satisfies $\Delta_d u_m=e_m$ on $Q_m$. We will use the integer comparison principle on every subset $S\subseteq Q_m$: if an integer $v$ satisfies $\Delta_d v\le3$ on $S$ and $v\ge u_m$ on its outer vertex boundary, then $v\ge u_m$ on $S$.
Here is a short proof, equivalent to \cite[Lemma~2.1]{Kaiser}. If the integer difference $u_m-v$ had a positive maximum, let $E\subseteq S$ be its maximizing set. Every edge leaving $E$ decreases the difference by at least one, so for $z\in E$,
\[
 e_m(z)\le3+\Delta_d(u_m-v)(z)
 \le3-(4-\deg_E(z))=\deg_E(z)-1.
\]
This is a forbidden subconfiguration, contradicting recurrence of $e_m$. We use coordinates $(x+(1/2,1/2))/m$ for the rescalings $m^{-2}u_m(x)$.

For $k\in\Z$, define
\[
 \Gamma_k=
 \overline{
 \left\{
 A\in\R^{2\times2}_{\rm sym}:
 \begin{array}{l}
 \text{there exists }v:\Z^2\to\Z
 \text{ such that }\Delta_d v\le k,\\[2pt]
 \displaystyle
 \liminf_{|x|\to\infty}
 \frac{v(x)-\frac12 x^TAx}{|x|^2}\ge0
 \end{array}
 \right\}}.
\]
This is a closed downward set with respect to the
positive-semidefinite order.

The integer-valued polynomial
\[
 q(x)=\frac{x_1(x_1+1)+x_2(x_2+1)}2
\]
satisfies $\Delta_d q=2$ and has quadratic part
$\frac12|x|^2$. Adding or subtracting $q$ therefore gives
\[
 \Gamma_3=I+\Gamma_1.
\]

For every $A\in\Gamma_k$ and $\epsilon>0$, there
exists an integer-valued function $v$ satisfying
\[
 \Delta_d v\le k,\qquad
 v(x)\ge\frac12 x^T(A-\epsilon I)x
 \quad\text{for all }x\in\Z^2.
\]
Indeed, choose a matrix in the set defining $\Gamma_k$
within $\epsilon/2$ of $A$ in operator norm.
The remaining quadratic gap absorbs the lower-order
error outside a finite set, and adding an integer
constant gives the inequality everywhere.

We also note that if $B<A$ in the strict
positive-definite order and $A\in\Gamma_k$, then
$B\in\operatorname{int}\Gamma_k$.

We now give the continuum identification argument for
the wired square with cutoff three, following the
scaling method of Pegden and Smart~\cite{PSconv}.
Although the Dirichlet problem studied in
\cite{PSstable} uses cutoff two, the local compactness
and comparison arguments apply to the present setting.
We include the details in order to state precisely the
criterion needed below.

\begin{lemma}\label{lem:identify}
Suppose $U\in C([-1,1]^2)\cap C^{1,1}_{\rm loc}((-1,1)^2)$, $U=0$ on the boundary, and $D^2U\in\partial\Gamma_3$ almost everywhere. Then $m^{-2}u_m$ converges locally uniformly to $U$ in $(-1,1)^2$, and the rescaled $e_m$ converges to $\Delta U$ in distributions there.
\end{lemma}
\begin{proof}
The bounds $0\le\Delta_d u_m\le3$ and the comparison with the one-variable quadratic $\tfrac32(i+m+1)(i-m)$ give $-Cm^2\le u_m\le0$ and, after using both coordinate directions, a bound tending uniformly to zero as the rescaled point approaches the boundary. Local compactness for discrete Poisson equations with bounded right-hand sides gives subsequential local uniform limits $V$; see \cite[Proposition~2.3]{PSconv} or \cite[Section~5.1]{Kaiser}. Integration by parts gives $0\le\Delta V\le3$ in distributions, and the boundary estimate gives $V=0$ on the boundary. In particular $V$ is twice differentiable almost everywhere in the second-order Taylor sense (\cite[Proposition~2.4]{PSconv}).

Fix a second-order Taylor point $x_0$ of $V$ and put $A=D^2V(x_0)$. Off $Q_m$ the zero extension has $\Delta_d u_m(z)=\sum_{y\sim z}u_m(y)\le0$, so $\Delta_d u_m\le3$ on all of $\Z^2$. The half-lattice shift tends to zero, and the unshifted rescalings have the same local uniform limit. Thus \cite[Lemma~4.1]{PSconv} gives $A-\epsilon I\in\Gamma_3$ for every $\epsilon>0$, and $A\in\Gamma_3$ by closure.

If $A$ were in the interior, we could choose $\epsilon>0$ with $A+2\epsilon I\in\Gamma_3$ and an integer $g$ with $\Delta_d g\le3$ and $g(z)\ge\frac12 z^T(A+\epsilon I)z$. Let $a_m$ be a closest lattice site to $mx_0-(1/2,1/2)$. Compare $u_m$ on a lattice ball of radius $rm$ about $a_m$ with
\[
 g(z-a_m)-g(0)+[m DV(x_0)]\cdot(z-a_m)+u_m(a_m)-1.
\]
Here brackets round each component to an integer. For sufficiently small fixed $r$ and then large $m$ along the subsequence, the positive quadratic gap of order $\epsilon r^2m^2$ dominates the Taylor, rounding and convergence errors on the outer boundary. At $a_m$ the competitor equals $u_m(a_m)-1$, contradicting integer comparison. Hence $D^2V\in\partial\Gamma_3$ almost everywhere.

If $U\ne V$, one of the differences $f=U-V$ or $f=V-U$ has a positive maximum. Choose $0<\theta<\max f$ and a smooth cutoff $0\le\zeta\le1$ supported in the open square, equal to one near $\{f\ge\theta\}$. Extend $\zeta(f-\theta)$ by zero to a surrounding ball. Its Laplacian is bounded since $\Delta f$ and $Df$ are locally bounded by interior Poisson regularity. Proposition~2.5 of~\cite{PSconv} gives a set of positive measure where this function is positive and its Hessian is negative definite. There $\zeta=1$, so at a common Taylor point the two Hessians $D^2U,D^2V\in\partial\Gamma_3$ are strictly ordered. This contradicts downward closure. Thus every subsequential limit equals $U$, and integration by parts gives convergence of the heights.
\end{proof}

\section{Hessian disks and the two graph maps}\label{sec:maps}
Use corner coordinates $(X,Y)=(1-x,1-y)$ in the sector $0\le X\le Y\le1$, and denote the potential in these coordinates by $F(X,Y)$. The corrected potential is $W=F-(X^2+Y^2)/2$. For $p=\nabla W$ write
\[
 z=X+iY,\qquad w=p_X-ip_Y.
\]
A symmetric matrix $H$ is represented by $(s,t)$, where
\[
 s=(H_{11}-H_{22})/2-iH_{12},\quad t=\tr H/2,\qquad
 H=\begin{pmatrix}t+\Re s&-\Im s\\-\Im s&t-\Re s\end{pmatrix}.
\]

For $t\ge0$, let $D(s,t)$ denote the closed disk
of center $s$ and radius $t$.
For matrices of nonnegative trace, the
positive-semidefinite order corresponds exactly to
inclusion of the associated disks:
\[
 H\le H'
 \quad\Longleftrightarrow\quad
 |s-s'|\le t'-t
 \quad\Longleftrightarrow\quad
 D(s,t)\subseteq D(s',t').
\]

Let $\mathcal B$ be the Apollonian band packing
generated, in each strip $k\le\Re s\le k+1$,
$k\in\Z$, by its two vertical bounding lines
and the circle of radius $1/2$ centered at $k+1/2$.
For a packed disk $C=D(s,t)$, write
\[
 H_C=
 \begin{pmatrix}
 t+\Re s&-\Im s\\
 -\Im s&t-\Re s
 \end{pmatrix}.
\]

In this normalization, the classification theorem
of Levine, Pegden and Smart
\cite[Theorem~1.1]{LPSmat},
\cite[Theorem~1.2]{LPStri},
takes the form
\[
 \Gamma_1=
 \{H:\tr H\le0\}
 \cup
 \bigcup_{C\in\mathcal B}
 \{H:H\le H_C\},
\]
where the union is over the proper circles
of the packing.

In particular, each $H_C$ belongs to
$\partial\Gamma_1$.
We call these matrices the \emph{peak Hessians}.
A matrix of trace zero associated with a point
outside the interiors of the packed disks also
belongs to $\partial\Gamma_1$.

Write $\mathcal B_0$ for the packing in the strip
$0\le\Re s\le1$, and denote by $C_j$ its disks
of radius $1/2$ centered at $1/2+ij$.

For a gradient graph with Hessian $H$, its
differential satisfies
\[
 dw=s\,dz+t\,d\bar z.
\]
Consequently,
\[
 \frac{dw}{dz}
 =s+t\frac{d\bar z}{dz}
\]
traces the boundary of $D(s,t)$ as the direction
of the nonzero real tangent vector varies.

Let $d$ be as in \eqref{eq:cubic}. Define the trapezoid $D=\{0\le X\le d,\ X\le Y\le1\}$, and the polynomial
\[
 F_0(X,Y)=X^2-(1+d)X+\tfrac12(Y-1)^2,\qquad
 p_0=\nabla(F_0-\tfrac12(X^2+Y^2))=(X-1-d,-1).
\]
This is the root patch ($C_0$). Let $O=(0,0)$, $A=(d,d)$, $B=(0,1)$, $Q=(d,1)$. For $0<\lambda<1$ the first transformation on $(z,w)$ is
\begin{equation}\label{eq:T} T(z,w)=\lambda(z,w+iz).\end{equation}
It shifts Hessian disks by $i$ and maps the root graph to that of
\[
 F_1(X,Y)=X^2-\lambda(1+d)X+\tfrac12(Y-\lambda)^2-XY,
 \quad p_1=(X-Y-\lambda(1+d),-X-\lambda).
\]
The gradients agree at $P=(1-\lambda,(1+d)(1-\lambda))$. There
\[
 F_0(P)-F_1(P)=(1-\lambda)\bigl[(1+\lambda)/2-(1+d)(1-\lambda)\bigr].
\]
Since $1-\lambda>0$, the values agree precisely when $\lambda=(1+2d)/(3+2d)$.

The second map is
\begin{equation}\label{eq:L}
 L(z,w)=\bigl(\rho(z-iw)+\lambda d(1+i),\; \rho w-\lambda(1+d)(1-i)\bigr).
\end{equation}
This induces the M\"obius transformation $M(s)=s/(1-is)$ in the ratio of differentials. If the graph has $p(O)=0$ and $p(A)=(-1,-1)$, the conditions $L(O)=(\lambda d,\lambda d)$ in physical coordinates and $L(A)=A$ with the original gradient yield
\begin{equation}\label{eq:params}
 \rho(d+1)=d(1-\lambda),\qquad \rho+\lambda(1+d)=1,\qquad
 \lambda=\frac1{1+d+d^2}.
\end{equation}
The two formulas for $\lambda$ are compatible exactly when \eqref{eq:cubic} holds. Put
\[
 \delta=1-\lambda,\quad h=(1+\lambda)/2=(1+d)\delta,
 \quad x_1=\lambda d,\quad q=x_1+2\rho.
\]
Then $P=(\delta,h)$, $x_1+\rho=\delta$, $q=h+\delta-d$, and $0<\delta/2<x_1<\delta<d<q<1$. These inequalities, and later contraction estimates, follow for instance from $0.583<d<0.584$, $0.519<\lambda<0.521$, $0.176<\rho<0.178$, obtained by substitution in the increasing cubic on $d>0$ and \eqref{eq:params}. In particular $\lambda d<\lambda$.

\section{The boundary pentagon by a finite-circle shear}\label{sec:pentagon}
Put
\[
 l(X)=\max(\lambda,X+h-\delta),\quad v(X)=\min(1,h+\delta-X),
 \qquad R=\{0\le X\le\delta,\ l(X)\le Y\le v(X)\}.
\]
The pentagon has vertices $B=(0,1)$, $(\delta/2,1)$, $P=(\delta,h)$, $(\delta/2,\lambda)$, $B_1=(0,\lambda)$. Its top and bottom polygonal sides are prescribed by $F_0$ and $F_1$ respectively. Instead of approximating the vertical line of the circle packing by circles of growing radius, we turn it into a finite circle by a shear of the gradient graph.
\begin{lemma}\label{lem:right}
There exists $F_R\in C^{1,1}(R)$, with values and gradients $F_j,\nabla F_j$ on the top ($j=0$) and bottom ($j=1$) polygonal sides, and $F_R(0,Y)=0$ on $BB_1$. For $W_R=F_R-(X^2+Y^2)/2$, its Hessian is a packed-circle peak of $\partial\Gamma_1$ almost everywhere, and
\begin{equation}\label{eq:Rsign}
 0\le (W_R)_{XX}\le1,\quad -1\le (W_R)_{YY}\le0,
 \quad -1\le (W_R)_{XY}\le0.
\end{equation}
\end{lemma}
\begin{proof}
Write $J=\begin{pmatrix}0&1\\1&0\end{pmatrix}$ and $W_j=F_j-|Z|^2/2$, where $Z=(X,Y)$. Use the unscaled shear
\begin{equation}\label{eq:shear}
 (Z,p)\longmapsto(\widehat Z,p)=(Z-Jp,p),\qquad
 \widehat W(\widehat Z)=W(Z)-p_Xp_Y.
\end{equation}
For a gradient field the potential formula follows from $p\cdot d\widehat Z=p\cdot dZ-d(p_Xp_Y)$. This is the linear part of $L$, without its dilation. It induces $M(s)=s/(1-is)$ on differential circles, because $\widehat z=z-iw$.

The three general circles $C_0,C_1,\{\Re s=1\}$ bounding the right gap map respectively to the three \emph{finite} circles
\[
 C_0,\quad C_*:=D(\tfrac18+\tfrac i2,\tfrac18),\quad C_1.
\]
These three finite circles are mutually externally
tangent. Moreover, $M$ maps the interiors of the
original disks $C_0$ and $C_1$ onto the interiors
of $C_0$ and $C_*$, respectively, and maps the
half-plane $\Re s>1$ onto the interior of the
new disk $C_1$.

The closure of the original bounded right gap
does not contain the pole $-i$. Its image is
therefore bounded and lies in the complement
of the interiors of the three image disks.
Since $M$ is a homeomorphism of the Riemann
sphere, this image is precisely the bounded
curvilinear triangular gap between
$C_0,C_*,C_1$.

M\"obius transformations preserve tangencies.
It follows inductively that $M$ identifies
the recursive Apollonian circle insertions
in these two gaps.

Thus, apart from the peak corresponding to
the original boundary line, every peak Hessian
of the finite triangulation is the shear image
of a peak Hessian corresponding either to
one of the two original disks $C_0,C_1$ or
to a descendant disk in the original right gap.

For such an original disk $D(s,t)$, the
containment in the band gives
\[
 t\le\Re s\le1-t,
 \qquad 0\le\Im s\le1.
\]
Hence the corresponding Hessian satisfies
\[
 0\le H_{11}\le1,\qquad
 -1\le H_{22}\le0,\qquad
 -1\le H_{12}\le0,
\]
which proves \eqref{eq:Rsign} for these matrices.

\emph{Contact data.} Shear the two given quadratic graphs using \eqref{eq:shear}, yielding quadratic polynomials $\widehat W_0,\widehat W_1$ with Hessians
\[
 H_0=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
 H_*=\begin{pmatrix}1/4&-1/2\\-1/2&0\end{pmatrix}.
\]
Here the physical shears of the original affine fields are invertible. Their third partner, representing the exterior side, is simply
\[
 \widehat W_2(\xi,\eta)=\tfrac12\xi^2-\xi\eta,\qquad
 H_1=\begin{pmatrix}1&-1\\-1&0\end{pmatrix},
 \qquad \widehat Z=(\xi,\eta).
\]
Indeed a boundary contact with $X=0$, $W=-Y^2/2$, $p_Y=-Y$ has $\xi=Y,\eta=Y-p_X$; the transformed gradient is $(\xi-\eta,-\xi)$ and the transformed value is $\widehat W_2(\xi,\eta)$. Thus the three polynomials match in value and gradient at the three contact points obtained by applying the shear to $B,B_1,P$:
\[
 \widehat B=(1,2+d),\qquad
 \widehat B_1=(1-\delta,2+d-3\delta/2),\qquad
 \widehat P=(1+\delta,2+d-3\delta/2).
\]
For $\widehat P$ use the match between $W_0$ and $W_1$; the displayed ordinate identities follow from $h=(1+d)\delta=(1+\lambda)/2$. The contact triangle is acute. To check explicitly the initial data of the LPS construction, let
\[
 H_-=\begin{pmatrix}1/4&-1/2\\-1/2&-1/3\end{pmatrix}.
\]
Then $H_j-H_-=v_jv_j^T$ for $j=0,*,1$, with $v_j=(3/2,1)/\sqrt3$, $(0,1)/\sqrt3$, $(-3/2,1)/\sqrt3$, respectively. These vectors are perpendicular to the corresponding contact chords. Reflecting the trace of $H_-$ gives the successor disk $D(7/24+i/2,1/24)$. The prescribed polynomials minus their rank-one squares along the contact chords agree (their Hessian is $H_-$ and their first jets agree at the contacts). Hence the initialization in \cite[Section~7.1, Theorems~7.1--7.2]{LPStri} applies, with precisely these polynomials (subtract $|\widehat Z|^2/2$ from their uncorrected convention). It gives $\widehat W\in C^{1,1}(S)$ on the convex hexagon $S$ of the triangulation. The prescribed polynomials hold on the three initial degenerate triangles; denote by $K\subset S$ the closed one for $\widehat W_2$. The peak Hessians of the finite triple and its descendants occur almost everywhere.

\emph{Undoing the shear.} Write $\widehat p=\nabla\widehat W$ and $\Psi(\widehat Z)=\widehat Z+J\widehat p(\widehat Z)$. On $K$ the map is $(\xi,\eta)\mapsto(0,\xi)$. On every other piece, its Hessian is of the form
\[
 \widehat H=H(I-JH)^{-1},\qquad
 H=\begin{pmatrix}a&b\\b&e\end{pmatrix}
\]
for an original peak with $0\le a\le1$, $-1\le e,b\le0$. Indeed the shear's differential circle is the image under $M$, and the physical differential $I-JH$ is invertible. Writing $D=1-2b-\det H\in[1,5]$, its entries are
\[
 \widehat a=a/D\ge0,\quad \widehat e=e/D\le0,
 \quad 1+\widehat b=(1-b)/D\ge1/5.
\]
On $K$ the same signs hold with $1+\widehat b=0$. For two points of the convex hexagon $S$, the difference of their images is $I+J\bar H$ applied to their difference, where $\bar H$ is a segment average of Hessians. If either endpoint lies outside $K$, a positive-length portion of the segment there has $1+\widehat b\ge1/5$. Hence
\[
 \det(I+J\bar H)=(1+\bar b)^2-\bar a\bar e\ge(1+\bar b)^2>0.
\]
The entrywise bounds also hold on exceptional segments by interior mollification and approximation, keeping a subsegment separated from $K$. Thus every point outside $K$ is the unique preimage of its image. On a small convex neighborhood disjoint from $K$ the determinant is at least $1/25$ and the entries are bounded, giving a local bi-Lipschitz inverse.

\emph{The image domain.} The six straight sides of $S$ come from the three initial degenerate triangles (\cite[Theorem~5.5, Definition~5.7 and the paragraph after Proposition~7.6]{LPStri}). In our reflected circle convention the tangent direction for a circle with center $s$ at contact with one of center $s'$ is $-\arg(s'-s)/2$ modulo $\pi$. Consequently the two outer slopes for $C_0$ are $-1,-2$ (at $\widehat B,\widehat P$); those for $C_*$ are $-1/2,1/2$ (at $\widehat B_1,\widehat P$); those for $C_1$ are $1,2$ (at $\widehat B,\widehat B_1$). The inverse physical affine differential is $I+JH_j$ on each of the three quadratic pieces. For $C_0$ the two slopes become $0,-1$, and for $C_*$ they become $0,1$. For $C_1$ both sides collapse onto $X=0$; their common vertex has $\xi=h$ (intersect the slope-$1$ and slope-$2$ lines). Thus $\Psi$ maps the boundary circuit of $S$ exactly onto the prescribed boundary circuit of $R$, with a redundant vertex at $(0,h)$. Moreover $K$ lies in its endpoint-tangent triangle by convexity of the Apollonian arc, so its entire image is $BB_1$.

\begin{center}
\begin{tikzpicture}[x=1.5cm,y=1.5cm,font=\small]
\fill[gray!12] (-1,-1.5)--(-.5,-.5)--(0,0)--cycle;
\draw[thick] (0,0)--(.5,-.5)--(1,-1.5)--(0,-2)--(-1,-1.5);
\draw[thick,blue] (-1,-1.5)--(-.5,-.5)--(0,0);
\draw[dashed,gray] (0,0)--(1,-1.5)--(-1,-1.5)--cycle;
\node[above] at (0,0) {$\widehat B$};
\node[left] at (-1,-1.5) {$\widehat B_1$};
\node[right] at (1,-1.5) {$\widehat P$};
\node[right] at (0,-2) {$S$};
\draw[->,thick] (1.65,-1)--(2.85,-1) node[midway,above] {$\Psi$};
\begin{scope}[shift={(3.15,-1.5)}]
\draw[thick] (0,0)--(.5,0)--(1,.5)--(.5,1)--(0,1);
\draw[thick,blue] (0,0)--(0,1);
\fill[blue] (0,.5) circle (1.1pt);
\node[left] at (0,0) {$B_1$};\node[left] at (0,1) {$B$};
\node[right] at (1,.5) {$P$};\node at (.35,.5) {$R$};
\end{scope}
\end{tikzpicture}

\small The finite hexagon and the pentagon. The shaded tangent triangle contains $K$; its two blue outer sides collapse to the vertical side of $R$.
\end{center}

Put $V=\operatorname{int}(S)\setminus K$. Each point of $\partial R$ already has a preimage on $\partial S$, so uniqueness off $K$ gives $\Psi(V)=\Psi(S)\setminus\partial R$. This nonempty set is open by invariance of domain and relatively closed in $\R^2\setminus\partial R$ by compactness of $S$. It is bounded, so it must be the interior component of the pentagon. Thus $\Psi(S)=R$. The interior has a unique inverse, and on the sides with $X>0$ that inverse lies on the corresponding side of $S$.

\emph{The potential.} On the interior of $R$ define
\[
 W_R(Z)=\widehat W(\widehat Z)+\widehat p_1(\widehat Z)\widehat p_2(\widehat Z),\qquad
 \widehat Z=\Psi^{-1}(Z),
\]
where subscripts $1,2$ on $\widehat p$ are its two components. Differentiating the generating-function identity gives $\nabla W_R=\widehat p\circ\Psi^{-1}$ (first almost everywhere by local bi-Lipschitzness, hence everywhere by continuity). On all noncollapsed pieces the inverse differential returns exactly the original peak $H$, by the invertible shear relation. The source exceptional set is null and remains null under the Lipschitz map $\Psi$. Thus $D^2W_R\in\partial\Gamma_1$ almost everywhere, with \eqref{eq:Rsign}. The Hessian bounds imply a uniform Lipschitz bound for the gradient on the convex interior of $R$, so the function and gradient extend to the closed pentagon. On the nonvertical sides the inverse recovers $W_0,W_1$ with their gradients, by the contact data and uniqueness of the preimages; the endpoints follow by continuity. Along the collapsed boundary the potential formula gives $\widehat W_2+\widehat p_1\widehat p_2=-\xi^2/2=-Y^2/2$, independently of the preimage in $K$. Compactness of $S$ justifies this boundary value by passage from the interior (all preimages of $BB_1$ lie in $K$, by injectivity off $K$). Adding $|Z|^2/2$ proves the lemma.
\end{proof}

\section{The graph iteration}\label{sec:iteration}
We construct a vector field on $D$ without assuming at first that it is a gradient. Let $p=(p_X,p_Y)$ be a Lipschitz vector field with the following boundary values:
\begin{equation}\label{eq:bc}
 \begin{gathered}
 p(O)=(0,0),\quad p=p_0\text{ on }AQ\cup QB,\quad p_Y(0,Y)=-Y,\\
 p_X(X,X)=p_Y(X,X).
 \end{gathered}
\end{equation}
Write its derivative matrix, with component index first, as
\[
 P_p=Dp=\begin{pmatrix}\alpha&\beta\\\gamma&\eta\end{pmatrix}.
\]
Take $\alpha_*=-1/2$ and impose the further almost-everywhere bounds
\begin{equation}\label{eq:bounds}
 \alpha_*\le\alpha\le1,\qquad -1\le\eta\le0,\qquad
 \beta,\gamma\le0,\qquad\det P_p\le0.
\end{equation}
This class is nonempty: on $OAB$ take the affine interpolation of $p(O)=0$, $p(A)=(-1,-1)$, $p(B)=(-1-d,-1)$, and on $AQB$ take $p_0$. On $OAB$ the derivative is
\[
 \begin{pmatrix}(d+d^2-1)/d&-(1+d)\\1-1/d&-1\end{pmatrix},
\]
with determinant $-1$ and all the asserted bounds. The interpolations coincide on $AB$.

\subsection{The graph maps do not fold}
In real coordinates, writing $J=\begin{pmatrix}0&1\\1&0\end{pmatrix}$ and $c=(x_1,x_1)$, the maps \eqref{eq:T} and \eqref{eq:L} read
\[
 T(Z,p)=(\lambda Z,\lambda(p-JZ)),\qquad
 L(Z,p)=(c+\rho(Z-Jp),\rho p-\lambda(1+d)(1,1)).
\]
The image under $T$ is immediately a graph, with derivative $P_p-J$. It obeys \eqref{eq:bounds}: the off-diagonal entries decrease by one and the determinant becomes $\det P_p+\beta+\gamma-1\le0$.

For $L$, the differential of its physical map is $\rho(I-JP_p)$, and
\[
 D_*:=\det(I-JP_p)=1-\beta-\gamma-\det P_p\ge1.
\]
In fact its physical map $\Phi_p(Z)=c+\rho(Z-Jp(Z))$ has a uniform inverse Lipschitz bound. For any pair $Z,Z'$, write $p(Z)-p(Z')=\bar P(Z-Z')$, where $\bar P$ is an average derivative along their segment. For exceptional segments, mollify in the interior and pass to a limit; boundary endpoints are approached from the interior. Only the convex entrywise bounds in \eqref{eq:bounds} are needed. Put $B=1-\bar\gamma\ge1$ and $C=1-\bar\beta\ge1$. Then
\[
 \det(I-J\bar P)=BC-\bar\alpha\bar\eta\ge BC-\tfrac12\ge\tfrac12 BC,
 \qquad
 (I-J\bar P)^{-1}=\frac1{BC-\bar\alpha\bar\eta}
 \begin{pmatrix}C&\bar\eta\\\bar\alpha&B\end{pmatrix}.
\]
Every entry of the inverse has absolute value at most $2$, so its Euclidean operator norm is at most $4$. Therefore
\begin{equation}\label{eq:nonfolding}
 |\Phi_p(Z)-\Phi_p(Z')|\ge\frac\rho4|Z-Z'|.
\end{equation}
This proves global injectivity, independently of the Lipschitz constant of $p$. In particular $L$ gives a Lipschitz graph over its physical image. Its derivative almost everywhere, by the bi-Lipschitz change of variables, is
\begin{equation}\label{eq:derivative}
 P'_p=P_p(I-JP_p)^{-1}
 =\frac1{D_*}\begin{pmatrix}\alpha&\beta+\det P_p\\\gamma+\det P_p&\eta\end{pmatrix}.
\end{equation}
The diagonal bounds in \eqref{eq:bounds} persist, as does the sign of the determinant, since $\det P'_p=\det P_p/D_*$. The off-diagonal entries lie in $[-1,0]$, because $D_*+\beta+\det P_p=1-\gamma\ge1$ and similarly for the other. These observations establish the necessary invariance even when the initial field is not conservative.

\subsection{Exact partition and boundary matching}
For $g(Y)=p_X(0,Y)$, the entrywise bounds and \eqref{eq:bc} give $g(0)=0$, $g(1)=-(1+d)$, and $g$ nonincreasing (the one-sided trace inherits the monotonicity from interior parallel lines). The physical image of $OB$ under $L$ is the graph of a function $Y'=\chi(X')$ for $x_1\le X'\le\delta$, given parametrically by
\begin{equation}\label{eq:chi}
 (X',Y')=(x_1+\rho Y,x_1+\rho(Y-g(Y))).
\end{equation}
On this curve the transformed vector is
\[
 (\rho g(Y)-\lambda(1+d),-\rho Y-\lambda(1+d))
 =p_1(X',Y'),
\]
by substitution. Furthermore $L(A)=A$, $L(B)=P$, and $L(Q)=(d,q)$ in physical coordinates. The image of $OA$ is the diagonal segment from $(x_1,x_1)$ to $A$, since $p_X=p_Y$ along $OA$. The sides $AQ,QB$ have the root field, whose graph is invariant under $L$: the root Hessian circle $C_0$ maps to itself, and the graph transformation fixes the point over $A$. Alternatively this invariance is verified by inserting $p_0$ and using \eqref{eq:params}. The images of these sides are the vertical segment from $A$ to $(d,q)$ and the line segment from $(d,q)$ to $P$. The latter has slope $-1$.

The curve \eqref{eq:chi} satisfies
\[
 X'\le\chi(X')\le X'+\rho(1+d)=X'+h-\delta=l(X')
 \qquad (x_1\le X'\le\delta),
\]
using $x_1>\delta/2$, and the equality at the right endpoint. Its left endpoint is $(x_1,x_1)$. Injectivity of the physical map implies that the boundary just described is a simple closed curve, and invariance of domain (or the Jordan curve theorem) identifies the image of $D$ as the closed region enclosed by it. Thus the whole image lies below the curve $\chi$ for $x_1\le X\le\delta$ and below the line $h+\delta-X$ for $\delta\le X\le d$, and above the diagonal. The inequality $\chi(X)>X$ in the interior also follows from injectivity. The other copy $T(D)$ is the trapezoid $0\le X\le x_1$, $X\le Y\le\lambda$; its top and right sides carry $p_1$. Both copies obey the symmetry condition on the diagonal.

The precise partition into these copies, the fixed pentagon and the quadratic regions is the following. Entries $[a,b]:p_i$ denote a vertical interval on which the field is $p_i$.
\begin{center}
\begin{tabular}{@{}ll@{}}\toprule
Horizontal range & Vertical sections, from bottom to top\\\midrule
$0\le X\le x_1$ & $[X,\lambda]:T$, $[\lambda,l]:p_1$, $[l,v]:R$, $[v,1]:p_0$\\
$x_1\le X\le\delta$ & $[X,\chi]:L$, $[\chi,l]:p_1$, $[l,v]:R$, $[v,1]:p_0$\\
$\delta\le X\le d$ & $[X,h+\delta-X]:L$, $[h+\delta-X,1]:p_0$\\\bottomrule
\end{tabular}
\end{center}
At $X=x_1$ the differing conventions agree on the shared vertical side of $T(D)$ since its field is $p_1$ there. At $X=\delta$ the pentagon collapses to $P$, where $p_0=p_1$. On every other interface the fields agree by the preceding boundary calculation and Lemma~\ref{lem:right}. The field in $R$ is $p_R=\nabla W_R$. In particular $p_{R,Y}(0,Y)=-Y$, so the outer boundary and the diagonal symmetry are preserved. The sign bounds \eqref{eq:Rsign} imply \eqref{eq:bounds} on $R$ (the determinant is nonpositive), and the quadratic fields satisfy them as well. Each piece is Lipschitz. Pasting finitely many closed pieces with a common bound along segments gives a Lipschitz field on $D$ (on a segment, use the common Lipschitz bound on its closed subsets lying in each piece and continuity at their intersections). Boundaries are rectifiable curves and have zero planar measure, so the derivative bounds hold almost everywhere.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=8cm,y=8cm,font=\small]
\def\d{0.5831563737}\def\lam{0.5199592250}\def\rho{0.1768232388}\def\del{0.4800407750}\def\hh{0.7599796125}\def\xx{0.3032175361}\def\qq{0.6568640138}
\fill[blue!12] (0,0)--(\xx,\xx)--(\xx,\lam)--(0,\lam)--cycle;
\fill[orange!20] (\xx,\xx)--(\d,\d)--(\d,\qq)--(\del,\hh)--(\xx,\xx)--cycle;
\fill[green!20] (0,1)--({\del/2},1)--(\del,\hh)--({\del/2},\lam)--(0,\lam)--cycle;
\fill[red!10] ({\del/2},1)--(\d,1)--(\d,\qq)--(\del,\hh)--cycle;
\fill[yellow!25] ({\del/2},\lam)--(\xx,\lam)--(\xx,\xx)--(\del,\hh)--cycle;
\draw[thick] (0,0)--(\d,\d)--(\d,1)--(0,1)--cycle;
\draw[thick] (0,\lam)--({\del/2},\lam)--(\del,\hh)--({\del/2},1);
\draw[thick] (\xx,\xx)--(\xx,\lam) (\del,\hh)--(\d,\qq);
\draw[thick] (\xx,\xx)--(\del,\hh) node[midway,sloped,above,inner sep=1pt] {$\chi$};
\node at (0.13,0.34) {$T(D)$}; \node at (0.48,0.57) {$L(D)$};
\node at (0.14,0.77) {$R$}; \node at (0.49,0.91) {$p_0$};
\node at (0.345,0.55) {$p_1$};
\node[left] at (0,0) {$O$};\node[right] at (\d,\d) {$A$};
\node[right] at (\d,1) {$Q$};\node[left] at (0,1) {$B$};
\node[left] at (0,\lam) {$B_1$};\node[above right] at (\del,\hh) {$P$};
\node[below right] at (\xx,\xx) {$A_1$};
\end{tikzpicture}
\caption{The first partition of $D$. The curve $\chi$ varies with the input gradient field; the straight segment shown is its value for the initial affine interpolation. All fixed boundaries agree with the vertical-section table.}
\label{fig:partition}
\end{figure}

\subsection{A direct uniform contraction}\label{sec:uniform}
In fact the partition construction is a contraction in the ordinary uniform norm on vector fields, even though the image of the second copy depends on the input. Denote the constructed field by $\mathcal Fp$. Let $p,\widetilde p$ be two admissible input fields, and set $E=\|p-\widetilde p\|_\infty$ (Euclidean norm of the vectors).

On the common $T(D)$ the difference is at most $\lambda E$. At a point $Z'$ belonging to both $L$ images let $Z,\widetilde Z$ be its preimages under $\Phi_p,\Phi_{\widetilde p}$. Estimate \eqref{eq:nonfolding} gives $|Z-\widetilde Z|\le4E$. By the physical shear identity the difference of the output fields there is $\rho J(Z-\widetilde Z)$, hence at most $4\rho E$. Outside the two $L$ images the other pieces agree, except where precisely one $L$ image meets the other's $p_1$ region. Such a point lies between the two curves \eqref{eq:chi}, whose vertical difference is at most $\rho E$. On its own $L$ image, integrate upwards to that image's upper boundary, where its field equals $p_1$. Both derivatives have entries bounded by one, so integration along the vertical segment gives a difference at most $4\rho E$ (use parallel interior segments and continuity if necessary). Thus
\begin{equation}\label{eq:supcontract}
 \|\mathcal Fp-\mathcal F\widetilde p\|_\infty
 \le \max(\lambda,4\rho)\,E< E \quad(E>0).
\end{equation}
Starting from the affine interpolation, the iterates $p_n$ consequently converge uniformly to a continuous field $p$, with no compactness argument for the graphs. They are locally uniformly Lipschitz away from $O$: at a point with $j$ initial consecutive outer $T$ symbols, the derivative is bounded by $C+j|J|$. Indeed the next symbol is either an $L$ (whose derivative is uniformly bounded by \eqref{eq:derivative}) or one of the fixed or initial fields, and each $T$ subtracts $J$. Since $Z\in\lambda^jD$ entails $|Z|\le\lambda^j\operatorname{diam}(D)$, the bound is at most $C'(1+\log_+(1/|Z|))$ for almost every $Z\ne O$. On compact interior neighborhoods these bounds pass to the uniform limit, which is locally Lipschitz there. The same holds locally up to the sides away from $O$. Boundary conditions persist; estimate \eqref{eq:nonfolding} passes to the limit and the partition formula holds in the limit because the physical images and the upper curves converge uniformly as compact graphs (it also follows by taking preimages along subsequences in compact $D$). In particular $G=\{(Z,p(Z)):Z\in D\}$ is a compact fixed graph. No nonconvex derivative constraint has been passed to a weak derivative limit.

\section{Verification of the Hessian condition}\label{sec:area}
The exceptional set is null by a particularly short covering argument. Let $G$ be the compact limiting graph and $N$ the points of $G$ not reached by applying finitely many graph maps to one of the nonrecursive pieces. By the fixed-point equation,
\[
 N\subseteq\bigcup_{|\sigma|=n}\sigma(G),
\]
where $\sigma$ ranges over words of length $n$ in $T,L$. With $\varphi=(1+\sqrt5)/2$, the Euclidean Lipschitz constants of the graph maps are $\varphi\lambda$ and $\varphi\rho$ (scalar multiples of the two shears with the orthogonal matrix $J$). Both are below one. Hence this is a cover of diameters uniformly tending to zero, with
\begin{equation}\label{eq:area}
 \sum_{|\sigma|=n}\operatorname{diam}(\sigma(G))^2
 \le \operatorname{diam}(G)^2[\varphi^2(\lambda^2+\rho^2)]^n\longrightarrow0.
\end{equation}
Here the factor is less than $2.619(0.521^2+0.178^2)<0.795<1$ (numerically $0.789662\ldots$). Thus $\mathcal H^2(N)=0$ directly from the definition of Hausdorff measure, and its physical projection is null as well. In particular no graph-area formula or global derivative integrability estimate is needed. The boundaries of the nonrecursive pieces have graph area zero: the polygonal boundaries and the curve \eqref{eq:chi} are rectifiable (the latter is monotone in both coordinates), and the graph lift on each such boundary has the fixed Lipschitz field there. All their graph images under finite words are null too.

The finite-circle construction in Lemma~\ref{lem:right} gives \emph{peak} Hessians almost everywhere, not merely matrices on the boundary of $\Gamma_1$. Thus only preservation of packed circles is needed; no argument concerning disks internally tangent to a packed disk, or residual points, is required in the recursion.

The actions of $T$ and $L$ on the Hessian
circles are induced by the M\"obius maps
\[
 \tau(s)=s+i,\qquad
 M(s)=\frac{s}{1-is}.
\]
Both preserve the collection of general circles
of $\mathcal B_0$.

Indeed, the translation $\tau$ fixes the two
bounding lines and sends $C_0$ to $C_1$.
The two triples consisting of the bounding
lines together with either $C_0$ or $C_1$
generate the same Apollonian packing.

The map $M$ fixes the left bounding line and
$C_0$, and maps the right bounding line to $C_1$.
The original generating triple and the image
triple belong to the same Descartes configuration:
the two possible circles tangent to the left
bounding line, $C_0$ and $C_1$, are the original
right bounding line and the smaller circle
in the left gap.

Thus the original and the transformed triples
generate the same collection of general circles.
Since M\"obius transformations preserve tangency,
both $\tau$ and $M$ preserve $\mathcal B_0$.

The fixed pieces have peak disks in $\mathcal B_0$ by \eqref{eq:Rsign} and Lemma~\ref{lem:right} for $p_R$, and by the formulas for $p_0,p_1$. Suppose a derivative on one of their finite images has a peak disk in $\mathcal B_0$. Its center has nonnegative imaginary part by the sign of the mixed derivative, and its radius is at most $1/2$. Thus the closed disk avoids the pole $-i$, and $M$ sends it to the bounded disk of its image circle. Both graph maps preserve symmetry and positive trace by \eqref{eq:derivative} and $Dp\mapsto Dp-J$. The transformed derivative is therefore the peak of the image disk. This proves the claim by induction.

At almost every point in a fixed graph piece, the field is differentiable. Its exceptional set has graph area zero by Lipschitz regularity. At a differentiability point, the projected differential of each transformed graph is invertible by the bounds; the differential of the transformed field is given by the derivative formulas already proved. The pointwise conclusion also follows directly by applying the inverse linear differential to the first-order expansion. This justifies iteration through finite words; images of the exceptional sets have graph area zero. By \eqref{eq:area}, we have proved
\[
 Dp=Dp^T,\qquad Dp\in\partial\Gamma_1\quad\text{almost everywhere on }D.
\]
In the interior of $D$, the continuous, locally Lipschitz field $p$ has zero distributional curl. Since the domain is convex, it is the gradient of a $C^{1,1}_{\rm loc}$ potential $W$, which extends continuously with its gradient to $D$ by boundedness and continuity of $p$. Normalize $W(O)=0$. This recovers a genuine potential without imposing a curl constraint on the initial interpolated field.

\section{Completion of the continuum potential}\label{sec:completion}
Put $F=W+(X^2+Y^2)/2$. On $OB$, $p_Y=-Y$, so the value of $F$ is zero there. Along $BQ\cup QA$, the gradient matches that of $F_0$ and the value agrees at $B$, hence $F=F_0$ on these sides. Extend into the remaining part $d\le X\le Y\le1$ of the sector by
\[
 F_{\rm cent}(X,Y)=\tfrac12[(1-X)^2+(1-Y)^2]-\tfrac12(1+d^2).
\]
Its gradient and value match those of $F_0$ on $X=d$. Its corrected Hessian is zero, a residual point of the packing, so the differential inclusion holds there too. The symmetry along the diagonal holds by \eqref{eq:bc} and for $F_{\rm cent}$; on $Y=1$ the normal derivative of $F$ vanishes (since $p_Y=-1$ there), also for $F_{\rm cent}$. Reflect across these lines in the sector, and return to $(x,y)$ coordinates. The resulting potential $U$ is continuous on the square, is zero on its boundary, and is locally $C^{1,1}$ in the open square: each finite linear gluing interface has matching gradients, and the only possible unbounded derivative growth occurs at boundary corners. Reflections, coordinate interchange and adding the identity Hessian preserve the appropriate translated packing condition (equivalently, they preserve the discrete lattice criterion). Thus $D^2U\in\partial\Gamma_3$ almost everywhere. Lemma~\ref{lem:identify} identifies it as the limit of the rescaled identity potentials.

By construction \eqref{eq:center} holds. Moreover in original coordinates the axial strip just outside $|x|=1-d$ and near $y=0$ has $F=F_0$ in the first sector. Indeed for $X\in(\delta,d)$ and $Y>h+\delta-X$ this follows from the partition; $q=h+\delta-d<1$. The value there equals $F_0$ since the gradient equals $\nabla F_0$ and the patch joins the side $Y=1$. Hence $\Delta U=3$ in an open region arbitrarily close to the axis just beyond the central square. Reflection extends this region across the axis.

\section{Exact height two, rather than weak convergence}\label{sec:discrete}
Write $H_m(i,j)=u_m(i,j)-[i(i+1)+j(j+1)]/2$, and let $r_m$ denote Kaiser's first separation index for the axial and diagonal traces of $H_m$, with $r_m=m$ if they never separate. By \cite[Corollary~3.6]{Kaiser}, $H_m$ is constant on $Q_{r_m}$, so $b_m\ge r_m-1$. His Proposition~4.3 gives, for $r_m\le j\le m-1$ and $r_m<m$,
\begin{equation}\label{eq:Kaiser}
 H_m(j,0)-H_m(0,0)\ge\left\lfloor\frac{(j-r_m)^2}{4}\right\rfloor.
\end{equation}
Put $S_{m,j}=H_m(j,0)-H_m(0,0)$ for $0\le j<m$. These are nonnegative integers: they vanish for $j<r_m$, and \eqref{eq:Kaiser} applies otherwise. If $j\ge r_m$, integrality and \eqref{eq:Kaiser} give $(j-r_m)^2\le4S_{m,j}+3$. Combining this with $b_m\ge r_m-1$ yields the finite estimate
\begin{equation}\label{eq:transfer}
 \boxed{\displaystyle b_m\ge j-1-\left\lfloor\sqrt{4S_{m,j}+3}\right\rfloor}
 \qquad(0\le j<m).
\end{equation}
For $j<r_m$ the same estimate is immediate, so it also covers the sentinel case $r_m=m$.
Let $a=1-d$ and fix $0<t<a$. With $j_m=\lfloor tm\rfloor$, the scaling limit and \eqref{eq:center} give $S_{m,j_m}/m^2\to0$. Dividing \eqref{eq:transfer} by $m$ gives $\liminf b_m/m\ge t$; letting $t\uparrow a$ proves the lower bound.

For a quantitative reading, put $z_\ell=((\ell+1/2)/m,1/(2m))$. If $z_0,z_j$ lie in the central square of \eqref{eq:center} and
\[
 E_m=\max_{\ell\in\{0,j\}}|m^{-2}u_m(\ell,0)-U(z_\ell)|,
\]
the quadratic correction cancels exactly, giving $0\le S_{m,j}/m^2\le2E_m$. Hence
\begin{equation}\label{eq:error-transfer}
 \frac{b_m}{m}\ge\frac jm-\frac1m-\sqrt{8E_m+\frac3{m^2}}.
\end{equation}
This converts a potential error into an explicit no-defect bound, but does not supply a rate for $E_m\to0$.

For the reverse inequality, suppose $b_m/m\ge a+\epsilon$ along a subsequence. Then the rescaled heights are identically two on every compact subset of $(-a-\epsilon,a+\epsilon)^2\cap(-1,1)^2$ for all sufficiently large $m$. Discrete integration by parts and Lemma~\ref{lem:identify} give $\Delta U=2$ there in distributions. This contradicts the open region with $\Delta U=3$ just beyond $x=a$ and near $y=0$, established in Section~\ref{sec:completion}. Thus $\limsup b_m/m\le a$, proving Theorem~\ref{thm:main}.

\begin{remark}[Scope of the proof]
The cubic itself is the constant announced by Sportiello. The independent construction here uses the contracting affine maps of the gradient graph, the exact collapsing shear of one finite LPS triangulation, and the covering estimate \eqref{eq:area}. The only microscopic input beyond standard recurrence and compactness is Kaiser's discrete rigidity estimate \eqref{eq:Kaiser}; it is what excludes individual defects in macroscopic sub-squares. The argument does not assert a rate for $b_m/m\to a$ or exact finite-size formulas. 
\end{remark}

\end{document}